\documentclass{amsart}
\usepackage[a4paper,margin=0.96in]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb,mathtools,lmodern,booktabs,xcolor,xurl}\usepackage[expansion=false]{microtype}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,hypertexnames=false]{hyperref}
\usepackage{longtable,array,calc}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\usepackage{graphicx}
\title[Routing after direction failures]{Preserving all-to-all timetables after direction failures in cyclotomic networks}
\hypersetup{pdftitle={Preserving all-to-all timetables after direction failures in cyclotomic networks},pdfauthor={C. M. Hong}}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\keywords{All-to-all routing, fault tolerance, Cayley graphs, scheduling}
\date{24 December 2026\quad \href{https://doi.org/10.5281/zenodo.25606508}{doi:10.5281/zenodo.25606508}}
\begin{document}
\begin{abstract}
A failed direction disables the same set of ports at every node of a Cayley network. Can the surviving packets keep their original routes and transmission times? We study a full-duplex, all-port exchange on $p^6$ nodes with $p^2-p+1$ direction classes. Using pointwise representation bounds, we give a shortest-path repair that keeps every unaffected transmission and completes each packet within three slots of injection. Its relative excess over the work bound is $O(b/p^2)$ for $b=o(p^2)$ failed classes. The finite results have independent certificates. On 117,649 nodes, every one-, two- and three-class outage admits an optimal repair preserving all unaffected transmissions. With the certified replacement moves fixed, the exact time for one failure under a three-slot span constraint is 1,319 slots, compared with 1,284 without the constraint. The three-class optimum is 1,359 slots except for 172 outages requiring 1,360. On 15,625 nodes, two optimal repairs use the same replacement moves but have peak transit populations of 352 and 80 packets per node.
\end{abstract}
\maketitle
\section{An all-to-all design problem}
Suppose each node of a communication network has one separate packet for each other node. A fault disables a common type of link throughout the network. Which routes must change? Can the system keep the schedule of every unaffected packet? How much transit storage does that decision cost?

We first study a logical interconnection network with $N=15625$ nodes. Section~\ref{seven} gives a second finite design. Theorem~\ref{multiple} gives the complete outage table through three failed classes on 117,649 nodes. Sections~\ref{frame} and \ref{repair} treat growing networks.

\paragraph{Service assumptions.} An undirected link carries one packet in each direction per synchronous slot. Each node can use every incident link simultaneously for transmission and reception. Packets are available at the start of the exchange. A packet received in slot $t$ can be forwarded from $t+1$ onward. There is no packet combining, replication or coding. A slot has abstract unit duration. Fault location is known before the exchange begins. Transit storage at the end of a slot counts received packets still to be forwarded. Source queues, completed deliveries and hardware pipeline registers are excluded.

For the first network the principal comparison is between two schedules on the same damaged network using the same unordered sets of hops for each displacement. Both attain the exact capacity bound. The first preserves the paths and timings of every packet that avoids the failed class. The second requires a global timing update and bounds packet residence after injection by three slots.

\begin{center}
\small
\begin{tabular}{@{}lrrrrr@{}}\toprule
Schedule & Outdegree & Slots & Peak transit & Max.\ span & Changed offsets\\\midrule
Nominal &84&519&84&3&0\\
Preserve unaffected routes &80&549&352&272&2076\\
Three-slot frames &80&549&80&3&15620\\\bottomrule
\end{tabular}
\end{center}
Span includes both the first and last transmission slot. Changed offsets count displacements for which the timed sequence differs from the nominal one. The peak transit counts are per node. The two recovery rows are feasible operating points. We make no claim that either buffer size is minimal.

\paragraph{Relation to earlier work.}
We distinguish the combinatorial ingredients from the fault-recovery claims. The list edge-colouring theorem of Borodin, Kostochka and Woodall \cite{BKW} converts pre-existing reservations to a local list-size test. The load guarantee in Lemma~\ref{round} is the partition-matroid case of Kir\'aly, Lau and Singh \cite[Theorem 2]{KLS}. We give the specialized argument to make its implications for transit storage explicit.

The intact graph is a generalized Paley graph. The regular action of its multiplicative connection set on neighbors puts it within the Frobenius graph setting of Zhou \cite{Z}, where optimal uniform routing and gossiping are known. Forwarding indices are surveyed in \cite{XX}, and the relation of the spectrum of generalized Paley graphs to code weights is studied in \cite{PV}. Our emphasis is on the damaged graph, the cost of preserving a specified timetable, and explicit short-path and mixing tests. The intact optimum serves as a reference. The finite certificates stand alone. The asymptotic application uses the pointwise lists in \cite{Codes}. The scheduling issue is how to limit both reconfiguration and residence time as network size grows.

\paragraph{How to read the guarantees.}
A completion bound concerns the final delivery in the exchange. A span bound concerns the time a packet spends between its first and last transmissions. Preserving a timetable imposes a third constraint, since a packet whose original route avoids the outage must keep its old slots. The following example shows why the distinctions matter. On the larger network a one-class repair finishes in 1,284 slots with a maximum span of 616. Reusing vacant slots gives 1,319 slots with span at most three. A simpler suffix-only policy needs 1,351. Both short-span policies allow packets to wait at their sources. The optimum in Section 7.1 concerns the first objective with preserved commitments.

\section{Topology and the fault model}
The nodes are the six-tuples of $\mathbb F_5^6$, also represented in the power basis of $K=\mathbb F_5[X]/(X^6+X+2)$. Set $g=2+2X$ and $\alpha=g^{744}$. The first $15624$ powers of $g$ run through all nonzero residues, verifiable by multiplication with reduction $X^6=-X-2$. Thus $\alpha$ has order 21. Direction class $j$ is the four-element set
\[
 S_j=\{a\alpha^{j-1}:a=1,2,3,4\},\quad 1\le j\le21.
\]
For each $b$ in the union $S$ of live classes, every node $x$ has the outgoing arc $x\to x+b$. These classes are disjoint since the orders 4 and 21 are coprime. Negation preserves each class, giving the full-duplex links. The intact set is the order-84 multiplicative subgroup of $K^*$.

One class failure deletes four outgoing and four incoming arcs at every node. Equivalently it deletes all edges within the parallel five-point lines of that direction. There are 31,250 lost undirected links, leaving 625,000 live links. This models a common failure of a whole set of move types. The physical layout and the probability of such a failure are external to the model. Multiplication by a power of $\alpha$ rotates all classes, so deleting class 1 is the canonical failure.

\paragraph{Shortest paths.}
A repeated class in a path can be combined into one step or deleted if the increments cancel. Commutativity therefore identifies the graph distance to displacement $u$ with the fewest nonzero coefficients in
\[
 u=\sum_{\text{live }j} b_j\alpha^{j-1}.
\]
The following distance counts include the origin. For comparison, the coordinate network uses three complementary copies of $\mathbb F_5^2$ and all nonzero moves inside each copy. It is the Cartesian product of three complete graphs of order 25.
\begin{center}
\begin{tabular}{lrrrrr}\toprule
Graph & 0&1&2&3&Distance sum\\\midrule
Intact&1&84&3108&12432&43596\\
One class lost&1&80&2824&12720&43888\\
Coordinate&1&72&1728&13824&45000\\\bottomrule
\end{tabular}
\end{center}
For the first two rows one forms $S$ and $S+S$. The stored schedules supply paths of at most three hops for every nonzero displacement. Checking membership in these first two sets certifies minimality and gives the counts. For the last row expand $(1+24z)^3$. The coordinate network has fewer ports and is a reference for a different resource budget.

\section{From displacement paths to time slots}
\paragraph{An example of aggregation.}
Suppose the path for $u$ uses increments $v,w$ in slots 2 and 5. A source $z$ sending to $z+3u$ uses $3v,3w$ at those times. At slot 5 the sender is $z+3v$. As $z$ runs through the network so does this sender. Thus one row of a schedule assigns the work of many packets. It also determines the storage needed at the ends of slots 2, 3 and 4. This example uses the field of five elements.

Consider more generally the additive group of a vector space over $\mathbb F_q$ with $m$ live one-dimensional directions and all nonzero moves in each direction. A \emph{job} denotes the traffic for all displacements on a single projective line, from every source. Each job comprises $(q-1)N$ packets. Choose a representative $u$ for each line. Give $u$ a list of moves in distinct directions and distinct slot labels. Use the moves in increasing slot order. For displacement $a u$ scale every move by $a\ne0$. Translate the resulting path by each source.

\pdfbookmark[2]{Lemma 1}{res1}
\begin{lemma}\label{job}
If no two jobs request the same direction in the same slot, this construction is conflict-free. Every requested direction uses all its arcs in that slot. Each job between its first and last transmission contributes exactly $q-1$ transit packets per node at a slot boundary.
\end{lemma}
\begin{proof}
Fix the job, a multiplier and one transmission. Its transmitting node is the source plus a fixed partial sum, a bijection on the sources. The chosen move therefore occurs exactly once out of every node. Distinct multipliers use the $q-1$ different moves of the direction. The same translation argument counts the packets waiting at a boundary. Increasing times ensure causality. Since the group is abelian, permutation of moves by time leaves the destination unchanged.
\end{proof}

If $\ell(u)$ denotes distance and $d=(q-1)m$, the total work is at least $N\sum_u\ell(u)$, while a slot contains at most $Nd$ transmissions. Thus for \emph{any} independent-packet routing under our model,
\[
 T\ge \left\lceil\frac{\sum_u\ell(u)}d\right\rceil.
\]
The same lower bound applies to peak directed arc load over the whole exchange. For a fixed selection of job paths, form the bipartite incidence graph between jobs and directions. Maximum degree $L$ suffices for scheduling in $L$ slots. To see this, add dummy vertices to equalize the sides and dummy edges, allowing parallel copies, to complete the graph to degree $L$. The degrees show that each subset has at least as many neighbors as vertices. Hall's theorem gives a perfect matching. Repeating on the remainder gives $L$ colors. Discard dummy edges and take colors as times. This proof is possible because the route order is free.

\subsection{Preserving an existing timetable}
Some jobs may be committed to their original slots. Call the remaining ones free. Suppose committed jobs do not conflict, and free paths have length at most $h$ with distinct directions. For each live direction $i$ let $b_i$ be the number of slots unused by committed jobs and let $r_i$ be the number of free jobs needing it.

\pdfbookmark[2]{Theorem 2}{res2}
\begin{theorem}\label{frozen}
For a network with $m$ live directions the prescribed free paths can be scheduled without changing the committed transmissions provided
\[
 b_i\ge\max\{r_i,\ m+h-2\}
\]
for every direction with $r_i>0$.
\end{theorem}
\begin{proof}
Process live directions in any order. For the current direction make a bipartite graph from the $r_i$ jobs to the $b_i$ available times. A job forbids only the times it already uses. It is adjacent to at least $b_i-h+1$ slots. Each slot is forbidden by at most $m-1$ jobs since each previously processed direction has used it at most once.

For a nonempty set $S$ of current jobs write $N(S)$ for its available neighbours. We check Hall's condition in two ranges.
\begin{enumerate}
\item If $|S|\le b_i-h+1$, the neighbours of any single member already give $|N(S)|\ge b_i-h+1\ge |S|$.
\item Otherwise $|S|\ge b_i-h+2\ge m$. A slot missing from $N(S)$ would be forbidden by every member of $S$, contradicting the bound $m-1$. Hence $|N(S)|=b_i\ge r_i\ge|S|$.
\end{enumerate}
The empty set satisfies the condition automatically. Match the jobs and proceed. At completion no free job has duplicate times and all reservations are respected. Apply Lemma~\ref{job}.
\end{proof}

\paragraph{A sharper test from list colouring.}
Give each free job--direction incidence the list of unoccupied slots at its direction. At that incidence the two degrees in the bipartite graph are the path length and $r_i$. The theorem of Borodin, Kostochka and Woodall \cite{BKW} supplies a proper edge colouring from these lists if
\[
 b_i\ge \max\{r_i,h\}\qquad(r_i>0).
\]
Hence, as soon as each active direction has at least $h$ idle slots, the necessary load inequalities $r_i\le b_i$ are sufficient. The stronger numerical hypothesis of Theorem~\ref{frozen} permits the elementary sequential implementation used in our finite verification.

The elementary test is a sufficient condition after paths are selected. It places no requirement on the pattern of idle slots in the committed schedule beyond their number. It gives no bound on holding time between successive hops.

\section{Certificates for the 15,625-node exchange}
\pdfbookmark[2]{Theorem 3}{res3}
\begin{theorem}\label{schedule}
The minimum exchange time and the minimum maximum directed arc load both equal 519 in the intact network and 549 after any one class loss. A shortest-path schedule attaining 549 can leave all unaffected packets on the nominal routes at the nominal times. A second shortest-path schedule at 549 completes each packet within three slots of its first transmission, counting the injection slot.
\end{theorem}
\begin{proof}
The work lower bounds are $43596/84=519$ and $\lceil43888/80\rceil=549$. For the nominal construction partition the nonzero displacements into 186 orbits of the order-84 multiplicative subgroup. In each choose a shortest expression of a representative. For every subgroup element multiply all moves of that expression by the element. In each successive hop this uses all 84 moves once as the multiplier varies. Translating by all sources saturates the arcs. Process the orbits consecutively. There is one orbit of length-one routes, 37 of length two and 148 of length three, taking $1+2\cdot37+3\cdot148=519$ slots. The schedule is equivariant under multiplication by $\alpha$ including the slot labels.

There are 3,906 projective jobs. A lost class occurs in 519 of them, once in every slot. Retain the other 3,387 jobs unchanged. For each affected job $u$ enumerate the shortest patterns $P_u$ using the twenty surviving directions. Given committed class loads $c_i$, the following binary feasibility system selects routes:
\[
 \sum_{p\in P_u}x_{up}=1,\qquad
 c_i+\sum_{u}\sum_{p\in P_u:\,i\in p}x_{up}\le549,\qquad
 x_{up}\in\{0,1\}.
\]
Here $i\in p$ means that direction $i$ is used by the pattern. Every coefficient in the incidence constraint is one because a shortest path uses each direction at most once.

The file \texttt{restored.csv} gives a feasible selection together with increasing slot labels. The total live direction loads are one at 546, five at 548 and fourteen at 549. The smallest number of available slots after the commitments is 49. Thus Theorem~\ref{frozen} applies with $m=20,h=3$. The actual certificate independently supplies the assignment. There are $20\cdot549-10972=8$ unused direction-slots, so aggregate arc utilization is $10972/10980=99.9271\%$. Exactly $4\cdot519=2076$ displacements change their timed routes. This is the minimum possible for this nominal timetable since each of these displacements originally traversed the lost class.

For the second recovery mode take precisely the same selected patterns, release the time commitments, and partition all jobs into 183 frames with at most three occurrences of any direction within a frame. The frame number of each job is supplied by the slot labels in \texttt{batched.csv}. The generating program recursively splits a group with $k$ frames into pieces with $k_1=\lfloor k/2\rfloor$ and $k_2=k-k_1$ frames. If a direction has current load $a$, allocate between $a-3k_2$ and $3k_1$ occurrences to the first piece. Binary variables indicate the jobs assigned to that piece. This search is only used to find the certificate. A frame has maximum incidence degree at most three and can be colored in three slots by the matching construction. Every packet finishes within its frame.

For independent verification read each CSV row as a displacement and a sequence of triples (time, class, multiplier). The displacement is the least integer encoding among its four scalar multiples, using $\sum_{j=0}^5u_j5^j$. Test that the sum equals the encoded displacement, the times increase and belong to the allowed range, classes are live and no class-time pair recurs. Expand the four multipliers to check coverage and compare with $S$ and $S+S$ for minimality. The program \texttt{verify\_schedule.py} also compares committed sequences, checks the frame constraints, and verifies that the two recovery tables use the same multisets of moves. Equivariance of the nominal table transfers the commitments to any lost direction by rotating to class 1 and back. No optimality assertion by the mixed-integer solver is needed.
\end{proof}

\paragraph{Storage and latency.}
A frame of three slots has two internal boundaries. Any packet waiting at the first boundary was injected in the first slot. Any packet waiting at the second must be delivered in the third. The respective sending and receiving capacities bound both populations by 80 per node. The certificate attains 80. In contrast, the preserved schedule reaches 352 and a maximum span of 272. Summing the per-node populations over all boundaries gives 29,168 and 137,676 packet-slots respectively. These totals include the mandatory one-slot transfer between consecutive transmissions. They exclude waiting before injection. A different assignment preserving the same commitments might lower the latter value.

For example, after class 7 fails, the frame schedule sends a packet from $012340$ to $231402$ in slot 340 using coefficient two on direction 6, reaching $210022$. In slot 342 it uses direction 12 with coefficient one. The included \texttt{route.py} produces the same answer from the six-tuples without a table of node pairs. One nominal table and one chosen recovery table suffice for all 21 possible failures. An uncompressed row can store a 14-bit displacement and three triples of 10, 5 and 2 bits respectively, coding multipliers one through four by zero through three and reserving slot zero for padding. This is 65 bits per job, about 31 KiB per packed table excluding indexing and code.

\section{Connectivity under node failures}
There are two different service requirements. The graph may remain connected while some pairs already need a fourth hop. We compute both thresholds under arbitrary node deletion, keeping the endpoints alive.

\pdfbookmark[2]{Theorem 4}{res4}
\begin{theorem}\label{cut}
The vertex and edge connectivities are 84 when intact and 80 with one class lost. The largest number of arbitrary deleted nodes for which \emph{every} surviving pair remains within three hops is five and two, respectively.
\end{theorem}
\begin{proof}
Let $B=S\cup\{0\}$ and let $A$ be one component after deleting a vertex cut. Then $A+B$ misses at least one entire component and $(A+B)\setminus A$ is contained in the cut. Let $H$ be the stabilizer of $A+B$. By Kneser's inequality \cite{K},
\[
 |A+B|-|A|\ge |B+H|-|H|.
\]
If $H$ is trivial this gives the degree $d$. Otherwise $H$ is a subspace of dimension $1\le j\le5$. Since $B$ spans, its projection contains at least $6-j$ independent directions and all their multiples. The last bound is at least $4(6-j)5^j\ge100$. Deleting all neighbors of one vertex attains $d$. The standard inequalities between vertex connectivity, edge connectivity and minimum degree give both equalities.

For the short-path assertion translate one endpoint to zero and write the other as $u$. Include the direct path if available. Use all common neighbors for paths of length two. In a maximum family of internally disjoint paths of length at most three, this choice is always possible. If a common neighbor appears on a longer path, replace that path by its two-hop shortcut through that neighbor. If it is unused, add the two-hop path.

Remove both endpoints and all common neighbors from the two respective neighborhoods. The remaining left and right vertex sets are disjoint. Connect $x$ on the left to $y$ on the right if $y-x\in S$. A matching is exactly a choice of additional internally disjoint three-hop paths. For a nonadjacent pair, a blocking set must remove all common neighbors and a vertex cover of this bipartite graph. By the bipartite matching theorem this requires precisely the common-neighbor count plus the maximum matching size. This proves sharpness for hop-limited failures, where an unrestricted connectivity theorem alone would not suffice.

The finite calculation \texttt{measure.py} uses one representative of each of 3,906 scalar orbits. For a left move $x$ and a right move $z$ it tests $u-x-z\in S$ for the middle arc, with $y=u-z$. It computes maximum matchings by augmenting paths. The minimum for nonadjacent pairs is six when intact, attained at $u=000121$ and 755 other nonzero displacements. After losing class 1 the minimum is three, attained at $u=000141$ and 287 others. These counts include all scalar multiples. Adjacent pairs keep their direct link. Subtracting one from each minimum gives the guaranteed numbers of node failures.
\end{proof}

These node-failure guarantees concern path existence. The exchange schedules were constructed with all nodes present. A failed intermediate switch can require new routing and scheduling decisions even when the diameter is unchanged.

\section{Mixing and the interpretation of walk counts}
Consider one packet starting at zero and choosing one live outgoing move uniformly and independently at each step, without a wait option. Write $P_t$ for its endpoint law, $U$ for the uniform law, and $w_t(x)$ for the number of length-$t$ walks ending at $x$. Translation gives the same distance from uniform at every starting node. Two independent walks from the same node have equal endpoints with probability $\sum_xP_t(x)^2$. At three steps this is the ordered third energy of the move set divided by $d^6$. It is a collision statistic for randomized paths. It does not measure peak traffic on a scheduled link.

For $v\in\mathbb F_5^6$ let $z_v$ count live columns orthogonal to $v$. A nontrivial character of a five-point line sums to zero over the line. Removing zero leaves $-1$, while a trivial character contributes four. The adjacency eigenvalues and the normalized excess collision probability are consequently
\[
 \lambda_v=5z_v-m,\qquad
 N\sum_xP_t(x)^2-1=\sum_{v\ne0}(\lambda_v/d)^{2t}.
\]
The second equality follows by orthogonality. We also compute total variation
$\frac12\sum_x|P_t(x)-1/N|$ directly by iterating
$w_{t+1}(x)=\sum_{s\in S}w_t(x-s)$ from $w_0=1_{\{0\}}$.
The program checks the two calculations of the collision probability as exact fractions through step seven.

\begin{center}
\small
\begin{tabular}{lrrrrr}\toprule
Network & $\max_{v\ne0}|\lambda_v|/d$ & TV at 3 & TV at 5 & TV at 6 & TV at 7\\\midrule
Intact & $24/84$ & .146689&.011846&.003752&.000966\\
One class lost & $25/80$ & .163349&.014899&.004750&.001386\\
Coordinate & $47/72$ & .662514&.307533&.203205&.133398\\\bottomrule
\end{tabular}
\end{center}
Thus in each of the first two networks the first step with total variation below one percent is six, by contraction of total variation. The diameter is three in both. Even a walk reaching every node with positive probability can still be quite uneven.
\begin{figure}[ht]
\centering
\includegraphics[width=.97\linewidth]{performance.pdf}
\caption{Left, total variation on a logarithmic scale. Right, the common per-node transit population after each slot in the two damaged-network schedules. The curves use exact finite counts.}
\end{figure}

\subsection{An equal-degree comparison}
The coordinate benchmark uses twelve fewer ports. To separate degree from the choice of moves, take a second 84-port graph on the same nodes. Use all nonzero scalar multiples of the columns
\[
 g^{a+558i},\qquad a\in\{0,28,389\},\qquad 0\le i<7.
\]
This is the closest single-lock competitor by number of vulnerable syndromes in the companion covering-code search. Multiplication by $g^{558}$ permutes the seven directions in each group, up to scalar factors. Thus three representative outages suffice. We evaluate this graph by the identical walk recurrence and disjoint-path program. Its intact maximum normalized nontrivial eigenvalue is also $24/84$, and its minimum short-path packing size is also six.
\begin{center}
\small
\begin{tabular}{lrrr}\toprule
Equal-degree comparison & TV at 3 & TV at 6 & Beyond three hops\\\midrule
All directions & .134069 & .003103 & 0\\
Lose a direction in group 0 & .151118 & .004172 & 0\\
Lose a direction in group 28 & .151645 & .004240 & 4\\
Lose a direction in group 389 & .147599 & .003963 & 0\\\bottomrule
\end{tabular}
\end{center}
The competitor has lower total variation at three steps in every row when compared with the corresponding intact or damaged cyclic design. Yet deleting one direction in the middle group leaves four destinations per source outside three hops. The walk test would favor this competitor for three-step randomization. A universal three-hop service requirement under one class loss rules it out. No schedule optimality comparison for this second graph is implied.

\section{A second exact exchange and its failure threshold}\label{seven}
We now use $117649=7^6$ nodes. Let $X$ denote the residue of the indeterminate modulo $X^6-4X^2-X-2$ over $\mathbb F_7$. The field check in \texttt{prime7/field.py} multiplies by $X$ from one until all $117648$ nonzero vectors have appeared once and the next vector is one. Thus all nonzero elements are units and $X$ generates them. Put $\alpha=X^{2736}$, of order 43. Here the indices are zero-based. Class $i$, $0\le i<43$, consists of the six nonzero base-field multiples of $\alpha^i$.

\pdfbookmark[2]{Theorem 5}{res5}
\begin{theorem}\label{sevenresult}
In this network the minimum full-duplex all-to-all time is 1249 slots intact and 1284 slots after any one class failure. The latter time is attainable without changing any unaffected transmission. With the same replacement moves and the same unaffected transmissions the minimum with maximum span three is 1319 slots, or 1351 if every replacement must wait for the entire nominal schedule to end. Every deletion of at most three classes leaves diameter three. Some deletion of four classes puts six displacements outside three hops.
\end{theorem}

\begin{center}
\small
\begin{tabular}{@{}lrrrrr@{}}\toprule
Schedule & Outdegree & Slots & Peak transit & Max.\ span & Changed offsets\\\midrule
Nominal &258&1249&258&3&0\\
Use available slots &252&1284&1254&616&7494\\
Reuse vacancies, span three &252&1319&252&3&7494\\
Append 34 short frames &252&1351&246&3&7494\\\bottomrule
\end{tabular}
\end{center}
\begin{proof}
There are $J=19608$ projective jobs indexed by $X^j$, $0\le j<J$, since the scalars form the subgroup generated by $X^J$. Multiplication by $\alpha$ shifts the index by 2736 modulo $J$. The orbits have length 43, with representatives $0\le j<456$. For each representative, rotate a shortest route with its slot labels to fill its orbit, correcting by a common scalar to obtain exactly the chosen representative of each job. The numbers of orbits at distances one, two and three are $1,117,338$. Allocating a consecutive frame of length equal to the distance for each orbit uses $1+234+1014=1249$ slots.

For a failure of class zero, release exactly the jobs that use it. There are 1249, one for each nominal slot, because no route repeats a direction and each direction is used once per slot. Their scalar copies account for $6\cdot1249=7494$ changed displacements. All other $110154$ displacements stay fixed. Rotating by $\alpha$ transfers the construction to every single failure because the nominal times are invariant under rotation.

The finite certificate is \texttt{prime7/exchange.csv}. Row $j$ specifies an ordered list of triples $(i,a,t)$ meaning a step $a\alpha^i$ in slot $t$. A blank recovery field retains the nominal row. The checker \texttt{check.py} verifies every index, scalar, increasing slot sequence, sum $X^j$, shortest length and exclusion of failed classes. It checks uniqueness of each class-slot pair across the jobs and verifies equivariance under the generating rotation. Lemma~\ref{job} then covers every ordered source and destination. To verify shortness, mark single directions, then mark the normalized pair sums $\alpha^i+a\alpha^k$ for all live $i<k$ and $a\ne0$. Any remaining job with a certified triple has distance three. The two nonzero distance histograms are
\[
 (258,30186,87204),\qquad (252,28890,88506).
\]
The required work per source is respectively 322242 and 323550, giving the matching bounds $322242/258=1249$ and $\lceil323550/252\rceil=1284$.

For the second recovery, \texttt{tail.csv} lists replacement jobs only. The checker compares their unordered moves with the first recovery, then checks the schedule with the same tests. The most heavily used live direction occurs 102 times among these jobs. Consequently a separate suffix using these selected moves needs at least 102 slots. The certificate uses exactly $34\cdot3=102$. This is an optimum for that fixed suffix problem. A sweep adding six per job at the first slot and subtracting six at the last gives the table's per-node transit peaks by Lemma~\ref{job}.

\paragraph{Reusing vacancies.}
Keep the nominal times of unaffected jobs and the unordered, signed moves of every replacement in \texttt{exchange.csv}. Only their order and transmission slots are free. A slot is available at a live class when no retained job uses it. In \texttt{prime7/hybrid.csv}, 362 released jobs fit into the available slots through 1249. Another 17 use slots 1250 through 1253 with span at most three each. The remaining 870 fit into 22 successive three-slot frames. This finishes at \(1249+4+22\cdot3=1319\). The certificate is checked directly by \texttt{verify\_hybrid.py}. A second checker, \texttt{expand\_hybrid.py}, expands the full set of displacements, tests shortest lengths and move conflicts, and measures peak transit.

\paragraph{Why 1318 slots cannot work.}
The two live classes 4 and 28 occur respectively 91 and 97 times in the replacement lists for failure zero. Call their uses through slot 1249 early. Assign nonnegative integer prices to released jobs and available class--slot pairs, with zero price unless listed in \texttt{prices.json}. The total price is 48. For every feasible timing of one released job touching the first 1249 slots the certificate verifies
\[
 \#\{\text{early uses in the job}\}
 \ \le\ \text{job price}+\sum_{\text{cells used}}\text{cell price}.
\]
Here a cell is a pair consisting of a class and a slot. To exhaust the timings, fix the slot of the first listed move, then put the others within two slots of it. Discard repeated times, unavailable cells and spans above three. The listed order imposes no temporal order. The latest slot needed is 1251, so timings crossing the boundary are included. There are 1506 choices across the jobs, 141 with a positive left side. Timings wholly after 1249 have zero left side.

Each job is selected once and each cell can be used at most once in a projective timetable. Summing yields at most 48 early uses. Thus \(188-48=140\) uses remain, at most two per slot. This proves the matching lower bound \(1249+70\). Equivalently one can sum over all actual packets, multiplying both job multiplicities and cell capacities by \(6\cdot117649\), since every retained projective cell uses all its directed ports. The price proof then gives the same bound even if copies are timed separately with the same prescribed moves. Rotation transports both certificates to any one failed class. Choosing different moves is outside this lower bound.

Finally \texttt{cuts.py} enumerates each support of size at most three and each assignment of nonzero weights with the first normalized to one. Reduce the exponent of the sum modulo $J$ and store the support under that job. A failure set blocks the job precisely when it meets every stored support. To test a budget $k$, take one remaining support, branch on each of its elements, delete all supports containing that element and recurse with $k-1$. An empty list succeeds and a nonempty list at budget zero fails. This is exhaustive because every transversal must meet the first support. It suffices to test the 456 orbit representatives as we range over all failure sets. No test succeeds with budget three. At budget four the classes $\{2,3,7,34\}$ block job 304. A scan of all jobs gives exactly six missed nonzero displacements for this deletion. The intact graph already has diameter three, so no deletion can reduce the diameter below three.
\end{proof}

\subsection{All outages of two or three classes}
\pdfbookmark[2]{Theorem 6}{res6}
\begin{theorem}[Exact completion with fixed unaffected traffic]\label{multiple}
Use the same 1,249-slot nominal timetable as in Theorem~\ref{sevenresult}. Every outage in the following table admits a shortest-path recovery attaining the stated minimum time. Every job avoiding the failed classes keeps its nominal moves and slots. Rotation adds a common index modulo 43.
\begin{center}
\small
\begin{tabular}{@{}lrrrr@{}}\toprule
Failed classes & Rotation classes & Outages & Work per source divided by 6 & Slots\\\midrule
Two & 21 & 903 & $54137$--$54143$ & 1321\\
Three, ordinary & 283 & 12169 & $54343$--$54358$ & 1359\\
Three, exceptional & 4 & 172 & $54361$ & 1360\\\bottomrule
\end{tabular}
\end{center}
The exceptional triples are the rotations of
$\{0,1,7\},\{0,6,7\},\{0,9,20\},\{0,11,20\}$.
\end{theorem}

\begin{proof}
\emph{Reduction.} No nonzero rotation can stabilize a proper nonempty subset of the 43 classes since 43 is prime. The two orbit counts are therefore $\binom{43}2/43=21$ and $\binom{43}3/43=287$. The timetable is equivariant under rotation, so a representative suffices. Encode an outage by its 43-bit mask and minimize the integer mask over rotations.

\emph{Lower bound.} For each representative mark the projective jobs reached by one live column. Mark those also obtainable by two columns by enumerating $x_i+a x_j$ with $i<j$ live and $a\in\mathbb F_7^\times$. Use the least marked distance. Every unmarked job needs at least three hops. The following certificate realizes that distance. If the sum of the resulting projective distances is $W$, the work bound is $\lceil W/(43-|B|)\rceil$. For example, the largest ordinary three-failure work is $54358$, two below $40\cdot1359$. The exceptional cases exceed that capacity by exactly one projective transmission.

In particular, the lower bound depends only on the live directions. If $n_i$ is the number of projective jobs at distance $i$ and the replacement witness has maximum length three, the check reduces to
\[
 W=n_1+2n_2+3n_3,\qquad
 40\cdot1359=54360<54361\le40\cdot1360.
\]
For three failures the last inequality explains why a single excess projective use forces a whole extra slot. The matching argument below is needed to show that no further slots are lost to frozen traffic.
\emph{Upper bound.} Release precisely the jobs that touched the outage. The file \texttt{prime7/multiple.bin} gives their replacement moves in increasing job order for each representative. For each job the verifier sums its moves in six base-seven coordinates and checks the target, lengths, absence of repeated directions and avoidance of the outage. In each live direction $i$, subtract the committed uses from the proposed slot count to obtain $b_i$. The verifier checks $r_i\le b_i$ and $b_i\ge m+1$, where $m=43-|B|$. Theorem~\ref{frozen} assigns distinct usable times without moving any committed transmission. A path can use its moves in this time order because addition commutes. No assertion about convergence of the route search is needed.

\emph{Exhaustion.} The checker \texttt{prime7/verify\_multiple.py} builds the rotation classes from all subsets and reconstructs the one- and two-hop lists from field coordinates. It checks 51,327 replacement rows for pairs and 1,029,356 for triples. The original rotation check in \texttt{prime7/check.py} supplies the transfer to the full set of outages. The certificate contains moves, with existence of times supplied by the matching argument. The program \texttt{prime7/replay.py} constructs all 308 representative timetables and checks slot conflicts and the preserved commitments directly. These recoveries do not carry the three-slot span guarantee.
\end{proof}

The indices matter for comparisons. With $\alpha=X^{2736}$ the distance counts at one, two and three hops are $(246,27594,89808)$ for $\{0,1\}$ and $(246,27630,89772)$ for $\{0,14\}$. Both require 1321 slots. For $\{0,1,2\}$ they are $(240,26334,91074)$, requiring 1359 slots.

\section{Short frames with a choice of routes}\label{frame}
The next argument allows each job to select its path and its frame together. For the general rounding theorem \cite[Theorem 2]{KLS}, take one element for each job, path and frame choice. The parts of the partition matroid are the jobs, each with rank one, and the resource sets consist of choices using a particular direction in a particular frame. Their maximum incidence is at most $r$. With zero costs and upper bounds $\lceil L/F\rceil$ the cited theorem gives precisely the following load estimate. For a related discrepancy formulation see \cite{DS}. We require only an upper bound on loads. This permits a smaller additive allowance than a two-sided count of fractional entries would give.

\pdfbookmark[2]{Lemma 7}{res7}
\begin{lemma}\label{round}
Let $r$ be a positive integer. Suppose every job has a finite menu of paths, each using at most $r$ distinct directions, with no direction repeated. Assign probabilities to the choices of each job, and let the largest resulting fractional direction load be $L>0$. For every positive integer $F$, one can deterministically select a route and one of $F$ frames for each job so that the load on each direction in each frame is at most
\[
 K=\lceil L/F\rceil+r-1.
\]
On a network as in Lemma~\ref{job} of live degree $d'$, this gives completion in $FK$ slots, span at most $K$ and peak transit at most $\lfloor K/2\rfloor d'$ per node.
\end{lemma}
\begin{proof}
Split each choice's probability equally among the frames. A variable is attached to a job, a path and a frame. Keep the sum for each job equal to one. Each resource row, indexed by a direction and a frame, initially has sum at most $L/F$. Freeze variables at zero or one. Drop a resource row permanently once its still fractional entries $x$ have
\[
 \sum(1-x)<r .
\]
At that moment the row's sum still equals its initial sum. Its eventual increase is strictly less than $r$, even if every one of its remaining entries rises to one.

Suppose $n>0$ fractional entries remain on $e$ jobs. Each of these jobs has fractional sum one and at least two fractional entries. Their total $\sum(1-x)$ is $n-e$. Each variable occurs in at most $r$ resource rows, so the number $a$ of retained rows satisfies $ra\le r(n-e)$. If $a<n-e$, the job and retained row equations have fewer than $n$ rows. If $a=n-e$, equality forces every fractional variable to occur in $r$ retained rows. On these variables the sum of retained rows equals $r$ times the sum of job rows. There is therefore a linear dependence also in this case.

Move along a nonzero null vector of these equations to the first endpoint of the unit box, fixing at least one more variable. For definiteness, use a fixed ordering of variables and Gaussian elimination with the first free coordinate set to one and the others to zero. Repeat until integral. Every final row load is strictly less than $L/F+r$, giving the stated integer bound. Since $K\ge r$, the bipartite edge coloring from Section 3 schedules each frame in $K$ slots. At boundary $t$ within a frame the number of active jobs is bounded by both $tm$ and $(K-t)m$, by counting transmissions already made and still required. Multiplication by $q-1$ in Lemma~\ref{job} gives the transit bound.
\end{proof}
For a fixed selection of paths of length at most three, put $L$ equal to its maximum load. Taking $F=\lceil L\rceil$ uses three-slot frames. Alternatively $F=\lceil\sqrt L\rceil$ gives time at most $L+3\lceil\sqrt L\rceil$ and span at most $\lceil\sqrt L\rceil+2$. The rounding proof is an existence algorithm. Its linear systems may be large.

\section{Repair across the cyclotomic family}\label{repair}
Let $p\ge5$ be prime, $K_0=\mathbb F_{p^6}$ and $H$ its multiplicative subgroup of order $h=p^2-p+1$. The intact directions are $\mathbb F_p x$ for $x\in H$. The set $B\subset H$ of $b$ failed classes leaves $m=h-b$ live classes and degree $d'=(p-1)m$. Write $d=(p-1)h$. We separate the scheduling proof from the arithmetic input. The two finite certificates above do not use the following input.

\paragraph{Arithmetic input from the companion manuscript.}
For a target $y\ne0$ let $A_3(y)$ count vectors of exactly three nonzero coefficients on $H$ with weighted sum $y$, and $A_{3,x}(y)$ those using $x$. Theorem 1, Theorem 5 and Sections 6--7 of \cite{Codes} give intact radius three for all primes under consideration. They give $A_{3,x}(y)\le p$ and, for $p\ge83$,
\[
 L_p=\frac{(h-10p)(p-18-7\sqrt p)}6\le A_3(y),
 \qquad U_p=\frac{p+7\sqrt p}2 .
\]
For each $y$ at most $10p$ columns fail the stronger inequality $A_{3,x}(y)\le U_p$. Therefore every nonzero target retains at least
\begin{equation}\label{R}
 R=L_p-\min\{bp,\ bU_p+10p^2\}
\end{equation}
weight-three vectors. For fixed $0<\eta<1/3$ and $b\le\eta h$, this lower bound is at least $(1/6-\eta/2-o(1))p^3$ uniformly. The large-prime repair conclusion below depends on these estimates. The scheduling theorem can also use any separately certified positive lower bound $R$ and incidence upper bound $p$.

\pdfbookmark[2]{Lemma 8}{res8}
\begin{lemma}\label{pair}
Every nonzero target has at most three weight-two vectors on $H$. Any two-dimensional $\mathbb F_p$-subspace contains at most three columns.
\end{lemma}
\begin{proof}
Here are the details relating the first assertion to the companion pencil calculation. Use the matrices of Section 3 of \cite{Codes}. In $M_y(s)$ the diagonal is $s$ and the entries at $01,21,20,10,12,02$ are the successive $p$-powers of $y$. For $x\in H$, $P(x)=M_x(1)$ has rank one. For distinct $x,t$ both pairs of left and right factors are independent because the factors determine the entry ratios. A two-column representation $y=cx+et$ lifts to $M_y(c+e)=cP(x)+eP(t)$ of rank two. Thus $c+e$ is one of at most three roots of the monic determinant cubic in $s$.

For any fixed such lift admitting a pair, let $v,w$ generate its right and left kernels. Neither has a zero entry. Indeed simultaneous cycling of both indices by two and raising entries to $p^2$ fixes the matrix. The same semilinear operation on vectors preserves each kernel, so any zero would propagate to every coordinate. The summands annihilate the two kernels separately by independence. A rank-one matrix of diagonal one with these kernels has entries $u_i/u_j$. Put $a_i=w_i u_i$, $d_i=v_i/u_i$, $n_i=w_i v_i$. Then $\sum a_i=\sum d_i=0$ and $a_i d_i=n_i$. With $z=a_0/a_1$ this gives
\[
 n_1 z^2-(n_2-n_0-n_1)z+n_0=0 .
\]
Each root fixes all ratios of $a$ and thus of $u$. At most two such normalized rank-one points are available. A pair uses both and has unique coefficients by independence. This proves the three-vector bound.

For the second assertion, any dependence of three distinct columns scales to $1+a u+c v=0$ with $u,v\in H$ and nonzero base-field coefficients. As $p^3$ acts by inversion, $a u^2+(1+a^2-c^2)u+a=0$, whence $u,v\in H\cap\mathbb F_{p^2}^\times$. Its order divides three. Fixing one of the original columns, all other columns in such a plane must belong to its coset of this same subgroup.
\end{proof}

\pdfbookmark[2]{Theorem 9}{res9}
\begin{theorem}\label{connect}
Whenever the live columns span $K_0$ over $\mathbb F_p$, both vertex and edge connectivity equal $d'$. In particular $m>2p$ suffices for spanning.
\end{theorem}
\begin{proof}
A hyperplane is $\operatorname{Tr}(a x)=0$ for $a\ne0$ by nondegeneracy of the trace pairing. On $H$ the six exponents of $x$ are $1,p,p-1,-1,-p,1-p$ modulo $h$. Multiplication by $x^p$ gives a polynomial of degree $2p$ with nonzero leading coefficient, so the hyperplane contains at most $2p$ columns.

For a minimum vertex cut, let $A$ be one remaining component and let $D$ consist of zero and the live moves. The boundary $ (A+D)\setminus A$ lies in the cut. The stabilizer $W$ of $A+D$ is a proper additive subspace since another component survives. Kneser's theorem \cite{K} gives boundary size at least $|D+W|-|W|$. At dimension zero this is $d'$. At dimension $j$ between two and five the quotient contains $6-j$ independent projected directions, giving at least $(p-1)(6-j)p^j>d'$ boundary points. At dimension one, at most one class lies in $W$ and at most three live columns project to the same projective direction by Lemma~\ref{pair}. The boundary thus has size at least $(p-1)p\lceil(m-1)/3\rceil\ge d'$ since $m\ge6$. The neighborhood cut and the standard inequalities between vertex connectivity, edge connectivity and minimum degree finish the proof.
\end{proof}

\pdfbookmark[2]{Theorem 10}{res10}
\begin{theorem}[Preserving nominal routes with three-slot span]\label{tail}
For the cyclotomic network above, assume intact covering radius three and that every nonzero target retains at least $R>0$ distinct weight-three coefficient vectors after the failure, with intact incidence at most $p$ per column. There is one nominal optimal schedule with span at most three. Denote its length by $T_0$. For any $b\ge1$ failed classes satisfying these bounds there is a shortest-path recovery that keeps the nominal path and time of every unaffected packet, changes at most $bT_0$ projective jobs, and uses at most
\begin{equation}\label{time}
 T_0+3\lceil L\rceil\quad\text{slots},\qquad
 L=b+7b(p-1)+\frac{bT_0p}{R}.
\end{equation}
The maximum span remains three or less. The transit peak is at most $d$ packets per node.

In particular, using \eqref{R}, for $b\le\eta h$, fixed $\eta<1/3$ and all sufficiently large primes, the time is $T_0+O_\eta(bp)$. Relative to the damaged capacity lower bound $T_{\min}$, it is at most
\[
 T_{\min}\bigl(1+O_\eta(b/p^2)\bigr).
\]
For $b=o(p^2)$ the utilization tends to one even with the three-slot span and unchanged nominal commitments.
\end{theorem}
\begin{proof}
\emph{Nominal transmission.}
Multiplication by $S=\mathbb F_p^\times H$ acts freely on nonzero displacements, with $(p+1)(p^2+p+1)$ orbits. For each orbit choose a shortest path for one representative and give it a separate consecutive frame of that length. Multiply the path by every element of $S$, then translate to every source. At each hop each outgoing move is used once per node. The schedule attains the work bound exactly and $T_0$ lies between the orbit count and three times that count. Each frame has at most three slots and at most $d$ packets per node in transit, since every packet advances in each frame slot. This is the intact symmetry mechanism of \cite{Z}.

\emph{Free jobs.}
Remove all transmissions of every job using a failed direction. Each direction was used once per slot in the projective description, so at most $bT_0$ jobs are released. Every retained path remains shortest because deletion cannot shorten distances. Put all replacement transmissions after the nominal schedule, leaving the unused nominal slots idle. We first bound a fractional load for replacements at an arbitrary live class $u$.

\emph{One and two hops.}
At most $b$ jobs had nominal distance one and we can charge all of them to the load bound at every $u$, whatever their new shortest paths. Among the other free jobs needing two live hops, deletion implies that the nominal distance also was two. Choose any live shortest path for each. Charge such a job to one failed class $v$ on its nominal path. Suppose its live path uses $u$. Normalize the displacement to give $u$ coefficient one. The two paths then satisfy
\[
 u+a w=c v+e t,
\]
where $w$ is the second live class, $t$ the other nominal class, and $a,c,e$ are nonzero. For $w\ne t$, fix $c$. The nonzero target $u-cv=e t-a w$ has at most six ordered two-column representations by Lemma~\ref{pair}. Each fixes the job. Thus at most $6(p-1)$ such jobs occur per $u,v$. If $w=t$, then $u-cv=(e-a)t$ and $e-a\ne0$. The plane spanned by $u,v$ contains at most one further column, so $t$ is fixed if it exists. The projective jobs with nominal support $\{v,t\}$ number at most $p-1$. This proves the total bound $7b(p-1)$, including the coincident-column case.

\emph{Three hops.}
Each remaining free job has live distance three. Assign it equal probabilities on all surviving weight-three representations of a fixed representative of that job. The fraction using $u$ is at most $p/R$ by the incidence hypothesis. Hence the three-hop contribution is at most $bT_0p/R$. The total fractional load at every live direction is bounded by $L$.

\emph{Rounding and time.}
Apply Lemma~\ref{round} to just these replacements, with the previously fixed paths treated as singleton menus. With $r=3$ and $F=\lceil L\rceil$ the frame length is at most three. An empty suffix requires no rounding. Its transit peak is at most $d'$. Deleting whole jobs from the prefix cannot increase its peak, and no transit packet crosses the boundary between the two phases. This proves \eqref{time}.

\emph{Comparison with capacity.}
Since $T_0=\Theta(p^3)$ and $R\gg_\eta p^3$, the suffix costs $O_\eta(bp)$. Deletion does not reduce any distance and lowers the degree, so $T_{\min}\ge T_0$. Division by $T_0$ gives the claimed ratio. All paths are shortest, so total transmission work is exactly the sum of the damaged distances over ordered pairs. Rounding the capacity bound up costs less than one slot. This proves the utilization assertion.
\end{proof}

The theorem bounds completion time and residence after injection. A packet held at its source until the suffix can wait throughout the nominal exchange. The three-slot guarantee is therefore a bound on in-network residence only. The theorem requires no repairs to traffic with a functioning path. It does require that the controller know the lost classes before transmission starts. For a fixed positive failure fraction the bound gives a constant-factor guarantee. The vanishing relative time loss is asserted only for subquadratically many failures.

\subsection{A different objective for a positive fraction of lost classes}
The bound just proved preserves commitments. Releasing them gives a second option. Here is a precise distinction between minimum distance and a three-hop budget. Let $\theta=b/h\le\eta<1/3$. All estimates in this paragraph are uniform for fixed $\eta$ and large $p$.

For each job choose a fractional route uniformly from its weight-three representations, even for jobs reachable in fewer hops. A live direction occurs in at most $\binom{m-1}{2}(p-1)^2$ projective representations across all jobs, by normalizing its coefficient to one. Zero sums only reduce the count. Dividing by \eqref{R} bounds the maximum fractional load by
\[
 \left(\frac{3(1-\theta)^2}{1-3\theta}+o(1)\right)p^3 .
\]
The coefficient increases on $[0,1/3)$, so one may substitute $\eta$ for $\theta$ here. To insist on shortest paths, use this rule for distance-three jobs alone. For each shorter job choose one shortest path. At each live direction those choices add at most $1+(m-1)(p-1)$, by counting the possible normalized one- and two-hop sums. Thus a valid shortest-path load bound is
\[
 \left(\frac{3(1-\theta)^2}{1-3\theta}+1-\theta+o(1)\right)p^3.
\]
These estimates are upper bounds on fractional loads. Apply Lemma~\ref{round} with $F=1$ for an additive two slots above the rounded load, or $F=\lceil L\rceil$ for three-slot frames. The first load calculation alone gives no assurance of shortest paths. Neither calculation is needed for Theorem~\ref{tail}.

\section{Design implications and limits}
For 117,649 nodes the three schedules use the same replacement moves and preserve the same commitments. With these moves a span of at most three costs exactly 35 extra slots over 1284. Peak transit drops from 1254 to 252 packets per node in the exhibited schedule. Restricting replacements to a separate suffix takes a further 32 slots and gives a peak of 246. We make no optimality claim for these storage figures or for the span-constrained time under alternative route choices.

In the 15,625-node example, when a control plane can replace only the routes that touched the lost class, the schedule preserving unaffected traffic changes $2076/15624$ of the displacement entries. If long in-network residence or buffer pressure is more expensive than reconfiguration, three-slot frames give the same completion time and change nearly all timing entries. The 80-packet bound is a consequence of the frame structure. At 1,024 bytes per packet the two measured peak transit populations correspond to 80 and 352 KiB of payload per node. Queue metadata and interface storage must be budgeted separately.

The schedules assume synchronized, equal-capacity links, all-port operation and one packet for every ordered pair. Unequal queues, serial interfaces, propagation differences, physical placement and mid-exchange failures require additional models. Neither uniform walk mixing nor all-to-all optimality implies low delay under arbitrary demand. The scope of the asymptotic result is the same logical traffic model. Hardware validation would require implementation of the slot controller, measurement of buffer occupancy under timing error, and comparison against a layout with the same transceiver and wiring budget.

\section*{Data availability}
The computational supplement includes the nominal and repaired timetables, a price certificate and independent checkers. In \texttt{prime7}, run \texttt{verify\_hybrid.py} to test the lower bound and prescribed moves, and \texttt{expand\_hybrid.py} to check every displacement. Both use the Python standard library. Optimization software is needed only to repeat the search.

\section*{Use of AI tools}
This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research.

\end{document}